\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\End}{\operatorname{End}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\newtheorem{theorem}[lemma]{Theorem}

\newcommand{\Proofgraph}{\tikzset{box/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=39mm}, ext/.style={box,dashed,draw=citeblue},result/.style={box,thick,fill=gray!9},go/.style={-Stealth,thin}}}
\title[Integral Tate classes and biquadratic descent]{Unbounded generation of integral Tate classes on powers of a biquadratic elliptic quotient}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Unbounded generation of integral Tate classes on powers of a biquadratic elliptic quotient}}
\begin{document}
\begin{abstract}
On a family of abelian threefolds over number fields no fixed
number of factors generates all integral Tate classes by products
and contractions. Inputs may be arbitrary invariant classes in
all degrees. The obstruction persists after adjoining every trace
from the three quadratic subfields. For elliptic curves with complex
multiplication split at two, a multiplier four works in every degree over the ground field.
A factor of two suffices for degree one in each factor. Over each quadratic
subfield only two specified classes on the fourth power need testing. We compute the remaining simultaneous tests, reducing
unbounded lengths to one sequence in degree one on each factor.
After tests through the fourth power, either integral Tate holds or a direct
summand of the defect grows linearly. Unbounded matrix rank
for one cycle per selected length detects the former case.
Under the same short tests a rank of $k$ certifies
surjectivity through length $k-1$.
In the other case the maximal rank is eventually constant,
and we determine that constant.
For the augmentation lattice and its dual we characterize bounded
generation by periodicity of Tate cohomology. For elementary
abelian groups of rank at least two, returning a permutation
factor of rank $p$ restores a uniform bound, and this rank is least.
\end{abstract}
\maketitle\tableofcontents

\section{Introduction}
Fix a number field $K$, a biquadratic extension $F/K$ with group
$G$, and an elliptic curve $E/K$ with all geometric endomorphisms defined over $K$. Consider the abelian threefold
\[
             A=(\operatorname{Res}_{F/K}E_F)/E
\]
with diagonal embedding. Write $H^j(Y)=H^j_{\mathrm{\acute et}}(Y_{\bar K},R)$
with $R=\Z_2$. A Tate class here is fixed over the specified field.
For intermediate fields $L$ put $G_L=\operatorname{Gal}(\bar K/L)$
and write
\[
 T_n^i=H^{2i}(A^n)(i)^{G_K},\qquad C_n^i=\cl(\CH^i(A^n)\otimes R).
\]
Here $\cl$ is the integral cycle class map and $n\ge1$,
$0\le i\le3n$. A per-position base is a positive integer $D$
such that $D^n T_n^i\subset C_n^i$ for all $n,i$. Thus $D=1$
means $T_n^i=C_n^i$ for every $n,i$. A uniform integer
killing these quotients is stronger than a base for an exponential
bound. Bounds of the latter type appear in Ercan \cite{ercan}.
Pineda Montoya and Men\dj u\v{s}i\'c \cite{precision}
study transfer defects and algebraic classes for restrictions
of scalars, including multiquadratic extensions. The quotient by
the diagonal used here replaces a regular lattice in degree one
by its augmentation kernel. At two, splitting the diagonal by
averaging over four coordinates is not integral. This change of
lattice is central to the obstruction, which concerns generation
by arbitrary invariant inputs of bounded size.

Diagrams use tensor products, permutations with cohomological signs,
$R$-linear combinations and Poincar\'e contractions of two slots by
integration on $A$. A ground-field input of length $j$ is any
element of any $T_j^i$. We even allow arbitrary traces from the
fields $F^H$, $H<G$, with no length bound on those extra inputs.
This means transfer of cohomology classes fixed over the indicated
field. No extra varieties are required as internal objects.

\begin{introtheorem}[No bounded generation]\label{ng}
For $E/K$ and $F/K$ as in the introduction fix $b\ge1$. On $2r$ copies
with $r>\max(b,2)$, the quotient of $T_{2r}^r$ by diagrams with
ground-field inputs of length at most $b$ and arbitrary extra
traces as above admits a surjection onto
\[
                          \F_2^{\,r-2}.
\]
Without the extra traces there is a surjection onto $\F_2^{\,r+1}$.
\end{introtheorem}
\pproof{png}

Suppose now $E$ has complex multiplication (CM) by the maximal order
of an imaginary quadratic field contained in $K$, with all endomorphisms
defined over $K$ and $2$ split. One may start with the order of
discriminant $-7$ and extend the number field of definition to
contain its endomorphisms before choosing $F$.

\begin{introtheorem}[A uniform multiplier]\label{descent}
Under these CM hypotheses the following inclusions hold over $K$:
\[
        4T_n^i\subset C_n^i,\qquad 2T_1^i\subset C_1^i,\qquad
        2(T_{2r}^r\cap H^1(A)^{\otimes 2r}(r))\subset C_{2r}^r .
\]
For any finite extension $K'/K$ with $\operatorname{Gal}(FK'/K')$
proper in $G$, integral Tate holds on the degree-one tensor components
of all powers. For image of order two, surjectivity on all components
of all powers is equivalent to realizing the two specified classes
of \eqref{doubletest} on the fourth power. For trivial image full
surjectivity holds.
Over $K$ integral surjectivity holds at every odd prime at which
the CM order splits.
\end{introtheorem}
\pproof{pdes}

Write $\epsilon(0)=\epsilon(3)=0$, $\epsilon(1)=-1$,
$\epsilon(2)=1$. For tuples $a,c\in\{0,1,2,3\}^n$ put
$|a|=\sum a_j$ and $s(a,c)=\sum_j(\epsilon(a_j)+\epsilon(c_j))$.
For each proper subgroup $H<G$ put
$T_n^i(H)=H^{2i}(A^n)(i)^{G_{F^H}}$.
Let $B_n^i$ be the sum of the images of the trace maps
$T_n^i(H)\to T_n^i$ for all proper subgroups $H<G$.
A sign specifies one of the two direct factors of the CM
order tensored with $R$, and hence one of the two summands
of $H^1(A)$ cut out by its idempotents.
Define $h_0=0$ and $h_j=j+1-h_{j-1}$ for $j\ge1$.

\begin{introtheorem}[Remaining cycle tests]\label{test}
Under the hypotheses of Theorem~\ref{descent}, after choices of bases and
with $t$ a nonnegative integer in the negative-degree cases,
\[
 T_n^i/B_n^i\simeq
       \bigoplus_{|a|=|c|=i}\F_2^{\,d(s(a,c))},\qquad
 d(s)=\begin{cases}
 h_{s-1}&s>0,\\
 1&s=0,\\
 \max(0,t-2)&s=-2t<0,\\
 t&s=-(2t+1)<0 .
 \end{cases}
\]
This is a quotient by cohomological transfers. An exact test for
cycles uses \eqref{full14}, the joint quotient by norms from $F$. For all powers, $D=1$ is
equivalent to surjectivity through length $4$ and realization,
for any one unbounded sequence of even lengths $2r$, of the pure
degree-one classes with the first $r$ slots of the first CM
character and the rest of the second, supported on that summand
alone. At each such length it suffices to lift $r-2$ basis
residues for $r\ge3$, with zero residues modulo norms in all other components.
\end{introtheorem}
\pproof{ptest}
In particular Theorem~\ref{dicho} below gives a stronger form
of the criterion. After the tests through four factors, one
cycle per chosen length suffices if its matrix ranks are
unbounded. No such sequence is assumed to exist.
Theorem~\ref{finitehankel} gives the finite-length version
and the eventual maximum of the ranks.

\subsection{Finite groups and integral tensor generation}
For the following three statements and Section~\ref{sec:stable24}
temporarily let $G$ be any finite group
and put $R=\Z_p$ for a prime $p$. In this setting $E$ denotes an elementary abelian group and
$r$ denotes its rank.
The geometric notation resumes in Section~\ref{png}. A lattice is a
finite free $R$-module with $G$-action. Use a finite alphabet
of lattices closed under duality up to specified isomorphisms.
Words are tensor products with diagonal action, including the
empty word $R$. On a word $T$ let $D_b(T)$ denote the span of
diagrams using invariant inputs of
length at most $b$ and contracting dual letters by evaluation.
All input words are allowed and there is no restriction on
the internal edges. Put $I(T)=T^G$. For these operations the
statement with multiplier one is $D_b(T)=I(T)$ for all words
at some fixed $b$. Its relation to the cycle map requires a
realization, as detailed below.

Say the alphabet has finite tensor type if only finitely many
isomorphism classes of indecomposable summands occur in its
words. Summands here and below are integral direct summands.
For $d\ge0$ let $\mathcal A_d$ consist of the summands of finite
direct sums of words of length at most $d$.

\begin{introtheorem}[A bound from direct summands]\label{finite24}
If $\mathcal A_{d+1}=\mathcal A_d$, then $b=2d+1$ suffices.
If the alphabet has finite tensor type with $s$ indecomposable
classes, there is such a $d\le s-1$. The finite tensor type
condition holds in either of the following cases.
\begin{enumerate}
\item Each letter has a basis permuted by a Sylow $p$-subgroup
$P$ of $G$. In this case one may take $s$ bounded by
$\sum_{Q\le P}[G:Q]$.
\item $P$ is cyclic of order at most $p^2$. In particular,
for $G=C_{p^2}$ the bound $b=8p+1$ works for every alphabet.
\end{enumerate}
\end{introtheorem}
\pproof{proofD}

The geometric application uses only even cohomology and finite
Galois actions.
\begin{introcorollary}[Integral Tate tests over the base]\label{geom24}
Consider a fixed finite list of smooth projective varieties
over a field $k$ of characteristic different from $p$.
Suppose their geometric $\Z_p$-cohomology is torsion-free,
concentrated in even degrees and the Galois actions on the
letters $H^{2i}(i)$ factor through a common finite quotient $G$.
Use Galois invariants over $k$ as target and cycles over $k$
with $R$ coefficients. If the equality in Theorem~\ref{finite24}
holds, surjectivity in all codimensions on all products with
repetition is equivalent to surjectivity through length $2d+1$.
If all targets through this length are realized after multiplication by a fixed positive integer $D$, then
$D^{\max(1,n-2d)}$ times the targets is realized at each length
$n\ge1$.
\end{introcorollary}
\pproof{proofD}

For the obstruction consider instead the following alphabet.
Let $h=|G|$ and let $U=\ker(R[G]\xrightarrow{\epsilon}R)$
where $\epsilon(g)=1$. Use the letters $U,U^\vee$. Equivalently
one may use the unimodular symmetric lattice $M=U\oplus U^\vee$
with hyperbolic pairing: expanding the components on every leg
recovers exactly the diagrams on the two letters, since only
opposite letters pair. Write $N(T)$ for the image of
$x\mapsto\sum_{g\in G}gx$ in $I(T)$. When $p\mid h$ we call
the $p$-adic Tate cohomology periodic if the graded ring
$S=\widehat H^*(G,R)$ contains a homogeneous unit of nonzero
degree.

\begin{introtheorem}[The obstruction with contractions]\label{stable24}
For the augmentation lattice and its dual a finite bound with
multiplier one exists exactly when $p\nmid h$ or the $p$-adic
Tate cohomology is periodic.

More precisely, let $G=E=(C_p)^r$, $r\ge2$. For all $m>b\ge6$,
\[
 D_b(U^{\otimes m})=N(U^{\otimes m}),\qquad
 \frac{I(U^{\otimes m})}{D_b(U^{\otimes m})}
 \simeq H_{m-1}(E,R)\simeq\F_p^{\,h_{m-1}},
\]
where
\[
 \qquad
 h_0=0,\quad h_j=\binom{j+r-1}{r-1}-h_{j-1}\quad(j\ge1).
\]
All $h_j$ for $j\ge1$ are positive. For $r=2$ one has
$h_{2i}=i$ and $h_{2i-1}=i+1$ for $i\ge1$.
For every $b\ge6$ the ideal of constant multipliers
$a$ such that $a I(T)\subseteq D_b(T)$ for every word $T$
is exactly $pR$ in this example.
\end{introtheorem}

\pproof{proofF}

\section{Proof strategy and dependencies}
\begin{center}
\Proofgraph
\begin{tikzpicture}
\node[ext] (a) {Stable cohomology\\\cite{brown,linck}};
\node[box,right=5mm of a] (b) {Augmentation lattice\\Lemma~\ref{aug}};
\node[ext,right=5mm of b] (c) {Elliptic images\\\cite{Serre,Lom}};
\node[box,below=8mm of a] (d) {Theorem~\ref{stable24}\\Proposition~\ref{essential24}};
\node[box,below=8mm of b] (e) {Degree one projection\\Section~\ref{png}};
\node[result,below=8mm of c] (f) {Monomial descent\\Theorem~\ref{descent}};
\node[result,below=9mm of e] (g) {Unbounded length\\Theorem~\ref{ng}};
\node[result,below=9mm of f] (h) {Joint cycle tests\\Theorem~\ref{test}};
\foreach \x/\y in {a/d,b/e,b/f,c/f,d/g,e/g,f/h} \draw[go](\x)--(\y);
\draw[go] (c)--(b);
\node[result,below=8mm of h] (i) {Rank tests\\\ref{dicho} and \ref{finitehankel}};
\draw[go](h)--(i);
\draw[go](d.south) |- ($(h.south)+(-9mm,-4mm)$) -- ($(h.south)+(-9mm,0)$);
\end{tikzpicture}
\end{center}
Dashed boxes indicate external inputs. Theorem~\ref{finite24}
also gives a positive criterion by finite tensor type, used in
Theorem~\ref{stable24} and Corollary~\ref{geom24}.
Theorem~\ref{aux24} uses Theorem~\ref{stable24} and Proposition~\ref{essential24}.
Theorem~\ref{test} and the stable pairing give Theorem~\ref{dicho}, followed by Theorem~\ref{finitehankel}. The projection uses the degree one lattice and pair tensors.
CM enters the positive geometric statements and the full list
of residual dimensions.
\section{Finite tests and the augmentation obstruction}\label{sec:stable24}
We use the finite-group notation of the last part of
the introduction.

\subsection{A finite test without a permutation basis}\label{proofD}
\begin{proof}[Proof of Theorem~\ref{finite24}]

We use Krull--Schmidt for lattices over a complete discrete valuation
ring. Indeed each equivariant endomorphism ring is finite over $R$,
complete, with $p$ in its Jacobson radical. Its quotient modulo
$p$ is Artinian and idempotents lift by completeness, giving
semiperfectness. Each strict step in the filtration adds a new
indecomposable class, starting with the unit. Equality at one
step implies $\mathcal A_d$ is closed under appending a letter
by tensoring a splitting.

For an invariant on more than $d$ letters choose its first
$d+1$ letters, forming a word $V$. Write
$\id_V=\sum_i f_i g_i$ with $g_i:V\to W_i$ and
$f_i:W_i\to V$ equivariant, $|W_i|\le d$. Applying $g_i$ on
these slots gives a shorter invariant. By induction it is available.
Insert $f_i$ as the invariant of $V\otimes W_i^\vee$ and contract.
The length of this input is at most $2d+1$. The sum gives the required
invariant. This proof needs no splitting idempotent among the
initial cycle classes and uses no division by a rank.

Every word $V$ is a summand of
$\operatorname{Ind}_P^G\operatorname{Res}_P^G V$. Indeed the map
$g\otimes v\mapsto gv$ has section
$v\mapsto [G:P]^{-1}\sum_{gP} g\otimes g^{-1}v$.
In case (1) the restriction splits as a sum of $R[P/Q]$.
Thus all indecomposables occur in the finite list $R[G/Q]$
and their number is at most the sum of its ranks. In case (2)
apply the same argument to the finite list of indecomposable
$RP$-lattices by the cyclic integral representation theorem
of Heller and Reiner \cite{HR}. For $C_{p^2}$ the classical
count is $4p+1$ over $\Z_p$. See Carnahan \cite[Section~5.2]{Carn}
for this count and the independent contributions of Roiter, Knee
and Troy. Substitution in $2d+1$ gives $8p+1$.
\end{proof}

The equality at a proposed $d$ is a finite linear test given
the action matrices. For each $V$ of length $d+1$ test membership
of $\id_V$ in the sum of the composition images
\[
 \operatorname{Hom}_G(W,V)\otimes_R\operatorname{Hom}_G(V,W)
       \longrightarrow \End_G(V),\qquad |W|\le d.
\]
Such membership gives a splitting through the corresponding
direct sum and conversely. One can compute the Hom lattices
by kernels and the image test by Smith form.

\begin{proof}[Proof of Corollary~\ref{geom24}]

Poincar\'e duality supplies the dual letters and integral K\"unneth
gives the direct sums of words. The short hypothesis realizes
a prescribed invariant supported on a single summand, with all
other components zero. Contraction is pullback to the diagonal
and proper pushforward in the paired variable. Starting induction
only above length $2d+1$, each term in the reduction uses one
short inclusion tensor and a strictly shorter invariant. Thus
one additional factor of $D$ suffices per step. Necessity for
surjectivity is immediate.
\end{proof}

In the Sylow permutation case there is a further simplification
if all finite extensions are included in both the hypothesis
and conclusion: it suffices to test the individual varieties
over every intermediate field in a fixed Galois splitting field
with group $G$. In fact for any finite extension let $H\le G$ be its
image and choose a Sylow subgroup $S$ of $H$. Conjugating a
permutation basis gives an $S$-permuted basis in each letter.
Every $S$-orbit sum of basis words is the transfer from its
stabilizer of a product of individually fixed basis elements.
Each element is realized by base change from the corresponding
intermediate field, and the stabilizer extension is taken in
the compositum with the splitting field. Finally restrict an
$H$-invariant to $S$ and transfer back, dividing by $[H:S]$.
This argument does not give a disjoint product bound over $k$.

\subsection{The augmentation lattice and periodicity}

\label{proofF}
\begin{proof}[Proof of Theorem~\ref{stable24}]

We give details because allowing arbitrarily many internal
edges could otherwise change an obstruction to products.

\smallskip\noindent\emph{Stable calculations.}
Quotient equivariant maps by those factoring through projective
$RG$-lattices. This is a tensor ideal since $R[G]\otimes_R V$
with diagonal action is free over $RG$ by
$g\otimes v\mapsto g\otimes g^{-1}v$ with trivial second action
on the target. Thus evaluation, coevaluation, symmetry and
contractions all descend. Maps from $R$ to $T$ become
$I(T)/N(T)$: factoring through a free module gives sums of
norms, and each norm factors through $R[G]$.

Tensor the augmentation sequence with $U^\vee$ and compare the
resulting surjection onto $U^\vee$ with the dual augmentation
sequence. Schanuel's lemma and Krull--Schmidt cancellation give,
for $h\ge2$,
\[
 U\otimes U^\vee \simeq R\oplus R[G]^{\,h-2}.
\]
Thus $U$ is invertible in the quotient. For $p\mid h$ evaluation
and coevaluation there are isomorphisms: their scalar composite
is $h-1$, a unit, and the endomorphism ring of the unit is
$R/hR$, local. The quotient maps $R\to T$ are identified with
$S^j$ where $j$ is the number of $U^\vee$ letters minus the
number of $U$ letters. Indeed tensoring with $U$ takes a
syzygy and tensoring with $U^\vee$ takes a cosyzygy. These
assertions follow by tensoring the two exact sequences above,
whose middle terms remain free. The stable description of
Tate cohomology gives cup multiplication by tensoring the
maps and identifying the powers. Equivalently one shifts one
map by the degree of the other and composes, which is the
same by functoriality of tensor product. For the usual
dimension shifting, cup products, graded commutativity and
identification $S^{-m}=H_{m-1}(G,R)$ for $m\ge2$, see
Brown \cite[Chapters V--VI]{brown}
(the integral formulas extend by flat base change).

Every permutation and evaluation on a tensor word identifies
invertible objects of the same degree in the quotient. Any two
such identifications differ by a unit of $S^0=R/hR$, because
tensoring with the inverse word identifies its endomorphisms
with those of the unit. To treat an arbitrary diagram, expand
its inputs into homogeneous words and first tensor all vertices.
Then perform the permutation and the pair evaluations on this
one word. This includes self-contractions and disconnected
components. A closed structural loop gives a scalar. Thus every
stable output is a sum of products of the stable input classes
times degree-zero scalars, without any bound on the number of
internal edges. In particular a bound $b$ implies that $S$ is
generated as a graded algebra by degrees from $-b$ to $b$,
since every stable class occurs on a pure word. Each degree
is a finite module over $R/hR$.

\smallskip\noindent\emph{Finite generation forces periodicity.}
For every word $T$, evaluation on $I(T)\times I(T^\vee)$
modulo $hR$ is nondegenerate on both stable quotients. To see
this, if all invariant functionals have value in $hR$ on
$y\in I(T)$, the rule $\lambda\mapsto\lambda(y)/h$ on
$I(T^\vee)$ extends to the full dual, since this invariant
sublattice is saturated. Write the extension as evaluation
at $x\in T$. The norm of $x$ is $y$, since invariant
functionals separate rational invariants by averaging.
Dualizing gives the reverse assertion. This proves the
perfect product pairing of $S^j$ with $S^{-j}$, since these
are finite modules over $R/hR$ and the dual with values in
$R/hR$ preserves order.

Suppose there is no homogeneous unit outside degree zero.
Every product of opposite nonzero degrees then lies in $pS^0$,
as an invertible product would give homogeneous inverses by
graded commutativity. Take a finite homogeneous generating
list and let $L$ be a common multiple of the absolute values
of its nonzero degrees. In a positive monomial of sufficiently
large total degree one can extract $v_p(h)$ pure powers of
degree $L$ from positive generators. Indeed after extracting
all such powers the unused positive degree is less than $L$
times the number of generators. The analogous extraction
works in the opposite degree. Reorder the two monomials and
pair the extracted powers. The product belongs to
$p^{v_p(h)}S^0=0$. By bilinearity the perfect pairing forces
$S^j=0$ for every sufficiently large $j$.

This is impossible. Restrict the complex regular representation
to $C_p\subseteq G$. There are $h/p$ copies of each character.
Writing $z$ for the first Chern class of a faithful character,
the Chern class in index $(p-1)h/p$ restricts to
$((p-1)!)^{h/p}z^{(p-1)h/p}$ by the Whitney formula.
The cyclic computation $H^*(C_p,R)=R[z]/(pz)$, $|z|=2$,
shows that all positive powers survive. Here the integral
Chern classes are taken on classifying spaces and mapped to
$R$ coefficients.

Conversely a homogeneous unit of degree $t>0$ gives a stable
isomorphism $R\simeq(U^\vee)^{\otimes t}$. Its inverse is
obtained by shifting the inverse class. Thus all words are
stably isomorphic to one of finitely many words, by reducing
their degrees modulo $t$. Stable isomorphism preserves the
nonprojective indecomposable summands with multiplicity. Indeed
if two maps are inverse up to a factorization of their error
through a projective, adding this factorization makes the first
object a summand of the second plus a projective. Apply this
both ways and use Krull--Schmidt. There are only finitely many
indecomposable projectives, all summands of $R[G]$. Apply
Theorem~\ref{finite24}. If $p\nmid h$ the same theorem applies
directly with trivial Sylow subgroup.

\smallskip\noindent\emph{The elementary abelian calculation.}
For $E=(C_p)^r$ the positive integral homology groups have exponent
dividing $p$, by the cyclic resolution and the split K\"unneth
sequence over $R$ applied successively. The same is true in
positive cohomology by universal coefficients. The cyclic
resolution modulo $p$ has dimension one in every degree after
passing to trivial coefficients, with zero differentials.
K\"unneth over $\F_p$ thus gives homology dimensions
$\binom{j+r-1}{r-1}$. The universal coefficient sequence in
homology gives exactly the recurrence in the theorem, using
that $H_0(E,R)$ is free. Strict increase of the binomial
coefficients gives positivity, and substitution gives the
stated formula for $r=2$.

The following argument explains the vanishing of products
in strictly negative degrees in this setting. Compare the
regular sequence method of Benson and Carlson \cite{BC}
and its extension to complete discrete valuation rings discussed
by Linckelmann \cite[Section~10]{linck}. Here the freeness
argument takes place after reduction in strictly positive degrees.
It does not require a regular sequence on the integral degree-zero
group $R/p^r R$.
Take $a,c\in S^2$ pulled back from the first two cyclic factors.
In strictly positive degrees reduction to cohomology with
$\F_p$ coefficients is injective by the exponent calculation.
The mod $p$ cohomology is free over the polynomial ring in
the reductions of $a,c$: by the cyclic two-periodic resolution
multiplication by its degree-two generator is the shift by two,
and K\"unneth separates the factors. This also holds for $p=2$,
where the degree-two class is the square of the degree-one
generator.

Given $x$ of strictly negative degree, take $q$ large enough
that $a^q x$ and $c^q x$ have strictly positive degrees.
Reduce the equality
$c^q(a^q x)=a^q(c^q x)$ there. Freeness and coprimality imply
that the reduction of $a^q x$ is a multiple of the reduction of
$a^q$. Its degree is less than $2q$, so it vanishes. Hence
$a^q x=0$. On the other hand multiplication by $a^q$ is
injective from every strictly positive degree, again by
reduction. By the perfect pairing it is surjective onto
every strictly negative degree. Thus $xy=0$ whenever $x,y$
both have strictly negative degree, by writing $y=a^q y'$.
In particular for $E=C_2^2$ all nonzero-degree groups are
killed by two, so the unit ambiguities from permutations act
trivially there.

For the pure output $U^{\otimes m}$, $m>b$, any contributing
monomial of total degree $-m$ contains at least two negative
vertices. Its stable class is zero, even with disconnected
components. This proves $D_b(U^{\otimes m})\subseteq
N(U^{\otimes m})$.

\smallskip\noindent\emph{Realizing the norms.}
For $h\ge3$ the displayed Schanuel splitting supplies a regular
lattice $A=R[G]$ as a retract of a two-letter word.
Temporarily allow $A$ and its dual. For $x_i$ in individual
letters $V_i$ use the invariant
$\sum_{g\in G}gx_i\otimes e_g$ with one regular leg.
Joining these legs by ternary equality tensors
$\sum_g e_g^{\otimes3}$ gives the norm of $\bigotimes_i x_i$,
since all labels agree. Use the orthonormal identification of
$A$ with its dual, direct pairing for two legs and the basis
sum for a single leg. Replace each regular edge by a pair of
dual two-letter words. At one end use the inclusion of $A$,
at the other the dual of its retraction. This leaves evaluation
unchanged and every expanded vertex has length at most six.
Thus $N(T)\subseteq D_6(T)$ for every nonempty word, by
linearity. This proves the quotient assertion.

Finally for a mixed word of nonzero degree the stable group
is killed by $p$, so $p I(T)\subseteq D_6(T)$. For degree
zero the stable group is already generated by products of
coevaluations, since they identify the unit with that word
in the quotient. The nonzero pure quotients prove optimality.
\end{proof}

The companion program \texttt{pcheck24.py} checks the stable quotient
for $C_2^2$ in lengths one through eight by computing the rank of
the norm modulo two on the augmentation basis. In positive length
the stable quotient is killed by two and the invariant lattice is
saturated, so its dimension is the rational invariant rank minus
this norm rank. The calculation is independent of the proof.

The last obstruction concerns generation of the entire lattice
by bounded invariant inputs. It does not identify the image
of a cycle map for an arbitrary realization. Even if every
short input is algebraic, an independent construction in high
degree can lie outside the indicated diagram span.

\subsection{Even after adjoining transfers and permutation letters}
Enlarge the operations as follows, still with pure output
$T=U^{\otimes m}$. Allow arbitrary auxiliary permutation
lattices with their orthonormal pairings, counting only
$U,U^\vee$ towards the input bound $b$. Also allow as inputs
$\operatorname{Tr}_H^E x$ on arbitrarily many original letters
for every proper $H<E$ and every $H$-invariant $x$, where
$\operatorname{Tr}_H^E x=\sum_{gH\in E/H}gx$. Denote the new
span by $D_b^+(T)$.

\begin{prop}[Surviving quotient]\label{essential24}
For $E=(C_p)^2$ and $m>b\ge6$, the quotient
$I(T)/D_b^+(T)$ is elementary abelian of rank
\[
  \begin{cases}
  \max(0,k-p),&m=2k,\\
  k,&m=2k+1.
  \end{cases}
\]
For $E=(C_p)^r$, $r\ge2$, set $L=(p^r-1)/(p-1)$.
When $m=2k>b\ge6$ and $k\ge L$, its rank is at least
$\binom{k-L+r-1}{r-1}$.
\end{prop}
\begin{proof}
Expand a diagram by fixing all permutation indices on its
internal edges and all cosets in its transfer inputs.
The assignments form an $E$-set and each summand is equivariant
in its assignment. An orbit with proper stabilizer contributes
a transfer from that stabilizer. A fixed assignment uses no
proper transfer and gives an ordinary diagram, since fixing
each individual index at a fixed basis point leaves invariant
inputs. Conversely all proper transfers are allowed. Thus
Theorem~\ref{stable24} identifies the enlarged span with the
sum of norms and the proper transfers.

By the perfect pairing in the proof of that theorem, the dual
of the remaining quotient is the kernel of restriction from
$H^m(E,R)$ to the product of $H^m(H,R)$ for proper subgroups.
Indeed evaluation of an invariant functional on a transfer
multiplies evaluation over $H$ by $[E:H]$ modulo $|E|R$,
and the stable pairing for $H$ is perfect modulo $|H|R$.
Restriction of $U$ is a syzygy of the trivial $RH$-module,
since restricting the augmentation sequence preserves
projectivity. Restriction therefore agrees with the usual
cohomology map by the naturality of dimension shifting.

For $r=2$ and $m=2k$ the $k+1$ monomials of degree $k$ in
$a,c$ form the whole cohomology group, by independence after
reduction and the dimension already computed. Restriction to
a cyclic subgroup generated by $(u,v)\ne0$ evaluates this
binary form at $(u,v)$ times the $k$th power of the cyclic
generator in degree two. This follows by taking $a,c$ to be
the first Chern classes of the coordinate characters. Vanishing
on a line is equivalent to divisibility by its defining linear
form. Thus vanishing on all lines means divisibility by the
product of their $p+1$ pairwise nonassociate forms, giving
dimension $\max(0,k-p)$. In odd positive degree all cyclic
targets are zero.

In general the $r$ coordinate Chern classes likewise span a
polynomial subspace in each positive even degree, by reduction
and the cyclic resolution on each factor. Take the product of
one nonzero linear form for each hyperplane in $\F_p^r$.
Every proper subgroup is contained in such a hyperplane.
Multiplying this product by arbitrary forms of degree $k-L$
therefore gives the claimed independent classes.
\end{proof}

\subsection{Returning a permutation factor changes the answer}
\label{return24}
We distinguish closing auxiliary indices from returning an
auxiliary state or the entire identity. Returning a state retains one invariant vector. Returning the identity retains the action on every vector, including non-invariant ones.
Here the property is uniform generation of a family of tensors.
The input bound counts only original letters, as in
Proposition~\ref{essential24}. Every input must be invariant.
For a permutation lattice $P=R[X]$, $X\ne\varnothing$, a
state return means generating $t\otimes c$ for every word $T$
and $t\in I(T)$ with a prescribed primitive $c\in P^E$.
A full return means generating $t\otimes\id_P$, identifying
endomorphisms with two auxiliary legs. Internal permutation
labels are allowed throughout. No extra transfers are needed
for the positive results.

\begin{theorem}[Sharp auxiliary rank]\label{aux24}
Let $E=(C_p)^r$, $r\ge2$. A uniform bound for a state return
exists if and only if $c_x\in pR$ for every $x\in X^E$.
A uniform bound for a full return exists if and only if
$X^E$ is empty. In particular for both tasks the minimum
nonzero permutation rank is
\[
                             p .
\]
One may take the input bound $\max(6,r+1)$.
\end{theorem}
\begin{proof}
An invariant coordinate functional at a fixed point detects
any unit coefficient of the state. For full return use that
coordinate on both legs. Either operation would yield ordinary
bounded generation with internal permutation labels, contradicting
Proposition~\ref{essential24} in large degree. A multiple of $p$
at a fixed point is harmless by Theorem~\ref{stable24}.

Take an orbit $E/H$ with $H$ proper. We show that $t$ on
restriction to $H$ has a bounded expression over $H$. The
case $H=1$ uses a basis expansion. For $H\ne1$, the restricted
augmentation lattice is the direct sum of its counterpart for
$H$ and free $R[H]$ modules: add the regular blocks into the
first block and keep the others. The same assertion holds for
the dual. Any invariant in a word with a free factor is a norm,
generated with regular permutation labels by the construction
in Theorem~\ref{stable24}. The remaining summand has stable
degree $s$ as before.

If $s<0$, restriction of the stable class of $t$ is zero.
Indeed positive cohomology of $E$ restricts onto that of $H$
since $H$ is a retract. Its transfer back is zero since the
index is divisible by $p$ and all positive cohomology is killed
by $p$. Transfer is adjoint to restriction for the stable
pairing, with multiplication by $[E:H]$ from $R/|H|$ into
$R/|E|$. This injection and perfectness prove the claim.
The argument applies also to a cyclic $H$.

If $s=0$, coevaluations realize a stable generator.
In positive degrees the integral cohomology of $H$ is generated
in degrees at most $\dim_{\F_p}H+1$. In detail, let $z_i$ be
degree-one mod $p$ coordinate classes. The integral Bocksteins
of these classes give the polynomial degree-two parameters.
Mod $p$ cohomology is a free module over their reductions
with basis the squarefree products of the $z_i$ by the cyclic
calculation and K\"unneth, including $p=2$ where the parameters
reduce to squares. Every positive integral class is a Bockstein
because multiplication by $p$ is zero. Pull integral parameters
out of the Bockstein by the coefficient sequence. The remaining
generators are Bocksteins of squarefree products, proving the bound.
Cancel opposite letters with coevaluations and realize each of
these generators on the corresponding short dual word. Products
then realize the required stable class, with any discrepancy a
norm. The projections and inclusions of restricted summands can
be absorbed into the vertices or used as equivariant two-leg
maps. This proves bounded generation of the restriction.

To lift the expression, attach to every $H$-invariant vertex
$v$ the tensor $\sum_{gH}gv\otimes e_{gH}$. For internal
permutation labels one may use restrictions of the regular
$E$-set, which contain the regular $H$-set as a summand.
Join the cosets by ternary equality tensors. With one index
left open this produces
\[
              \sum_{gH}gt\otimes e_{gH}
                    =t\otimes\sum_{gH}e_{gH}.
\]
With two equal indices left open it produces the identity
on the orbit. An expression without vertices uses a scalar
vertex. Adding the results over the orbits, with the prescribed
coefficients for state return, proves sufficiency. An orbit
of index $p$ works, and every smaller nonempty permutation
set consists of fixed points.
\end{proof}

Contracting the returned constant vector with its dual in
the smallest example gives $p$, not a unit. This is the exact
place where returning and removing an auxiliary factor diverge.

\section{Projection to the augmentation lattice}\label{png}
We return to the notation of Section~1. The group $G$ is now the
Klein four group, $U$ its augmentation lattice at two, and the
letter $E$ again denotes the elliptic curve. Write $P=H^1(E)$.

\begin{lemma}\label{aug}
One has $H^1(A)=U\otimes P$. With a choice of orientation,
\[
       \left(\bigwedge^j U\right)_{0\le j\le3}
                     \simeq (R,U,U^\vee,R).
\]
For a ground-field Tate tensor any coefficient obtained by expanding
the $P$ coordinates in an integral basis is $G$-invariant on the
$U$ coordinates.
\end{lemma}
\begin{proof}
After extension to $F$, subtracting the first coordinate from the
other three splits the quotient map. Its pullback identifies
$H^1(A)$ with the kernel of summation on four copies of $P$,
independently of the splitting. Each nontrivial translation on $G$
is a double transposition. Its determinant on $U$ is one, and the
exterior pairing into $\bigwedge^3 U$ is perfect. Cohomology is the
exterior algebra by K\"unneth for the product of elliptic curves.

For the coefficient assertion we use connectedness of the rational
Zariski closure of the Galois action on $P$. For a non-CM curve
this follows from Serre's open image theorem \cite{Serre}. For CM
with all endomorphisms defined over $K$, the closure is the
Cartan torus by the CM image theorem \cite[Theorem~1.5]{Lom}.
Indeed the action on the tangent line embeds the endomorphism
field into $K$ when all endomorphisms are defined there.
The finite-index assertion for the Tate module gives the same
Zariski closure on its dual in degree one. Only rational
connectedness is needed here, also for a nonmaximal order.
In each case $G_F$ has the same closure since it has finite index.
Twists are powers of the inverse determinant on $P$. An invariant
of $G_K$ is fixed separately by the image acting on $P$ and its
twists, since this holds on $G_F$ and is Zariski closed over
$\Q_2$. Cancelling that action leaves $G$ acting alone. This
identity on the rational space holds on its free lattice. The same
reasoning works for the inverse image of every subgroup of $G$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ng}]
Choose an integral symplectic basis of $P$ with respect to a
generator of $R(-1)$. On forgetting the Galois action on the basis
directions, each copy of the full cohomology of $A$ becomes a
direct sum of
\[
                 \bigwedge^a U\otimes\bigwedge^c U,
                       \qquad 0\le a,c\le3 .
\]
The choice concerns coefficient extraction, with no assertion of
algebraic projectors. Poincar\'e duality pairs complementary
exponents by evaluation up to a sign and a unit. Indeed cup product
is exterior multiplication separately on both summands of
$U\oplus U$, followed by the top trace. Thus any ordinary vertex
expands into invariant words of length at most $2b$. Transfer
vertices expand into transfers because the individual coefficients
before transfer have trivial action in the $P$ directions by the
lemma's proof.

Project to $H^1$ on each factor and take the coefficient of the
first basis vector in odd slots and the second in even slots.
This gives a surjection onto $(U^{\otimes 2r})^G$. In fact tensor
any such invariant with $r$ copies of the alternating element of
$P^{\otimes2}(1)$, normalized to have coefficient one in that order.
The result is a Tate class by the determinant identity, with the
prescribed projection. On diagrams the projection lands in the
bounded span of Theorem~\ref{stable24} or its enlargement in
Proposition~\ref{essential24}. Here we need only an inclusion, with bound $2b$ on the
ordinary letters. Indeed $2r>2b$, so every product contributing
to stable degree $-2r$ uses at least two negative-degree
vertices. Its stable class is zero by the negative product
argument of Theorem~\ref{stable24}. The lower threshold six in
that theorem is used only for the converse inclusion of the
norms. Without the extra traces the projected span is therefore
contained in the norms. The quotient by norms has dimension
$h_{2r-1}=r+1$. With extra traces, expanding coset assignments
as in Proposition~\ref{essential24} places the projected span
inside the sum of the proper transfers, which includes the norms.
The annihilator of that sum is the space of degree-$r$ binary
forms vanishing on the three rational lines, of dimension $r-2$.
This annihilator computation has no bound on vertex size.
In particular the argument includes $r=3$, where $2r=6$.
The surjective coefficient projection now gives both quotient
maps of Theorem~\ref{ng}.
\end{proof}

The proof allows auxiliary permutation labels through the given
finite quotient in the version with traces. Internal identification
of positions by cup products can also be included by increasing
the fixed bound to at least three, since the small diagonal is a
three-factor vertex. This still precludes any uniform bound.
The theorem concerns the entire invariant lattice. It does not
say that the missing classes are nonalgebraic.

\section{Integral geometric descent}\label{pdes}
Assume the CM hypotheses of Theorem~\ref{descent}. The two
idempotents of the split CM order over $R$ give rank-one
summands $P_+,P_-$ of $P$. Write $\chi_+,\chi_-$ for their
characters. The action over any finite extension is Zariski dense
in the two-dimensional torus by \cite[Theorem 1.5]{Lom}. Thus in
degree $2i$ with twist $i$ only terms with $i$ letters of either
sign can contribute. Call them balanced. Conversely the character
of every balanced word cancels against the twist. Taking exterior
powers gives
\begin{equation}\label{word14}
 T_n^i=\bigoplus_{|a|=|c|=i} W(a,c)^G,\qquad
 W(a,c)=\bigotimes_{j=1}^n
       \left(\bigwedge^{a_j}U\otimes\bigwedge^{c_j}U\right).
\end{equation}
This is an identity on lattices after choosing generators of the
two character lines paired to one. Over $K'$ replace $G$ by the
image of $G_{K'}$.

\begin{lemma}\label{mon}
On a product of split copies of $E$, every balanced basis monomial
is the class of a cycle with $R$ coefficients. The same holds on
a product of copies of one fixed quadratic twist of $E$.
\end{lemma}
\begin{proof}
The class of the diagonal less the two axes realizes the middle
pairing. Composition on one factor with the two CM idempotents
separates the two ordered opposite-sign terms, each with unit
coefficient by perfect duality. The idempotents act by $R$-linear
combinations of algebraic correspondences: the CM order is free
of rank two, and one uses the graphs of a basis of endomorphisms
on the middle part. Quadratic twisting by $[-1]$ preserves these
endomorphisms. Pair the plus letters with the minus letters. A
pair in one factor is a point class up to a unit. Take products
of the other pair classes and pull back to the requisite slots
by repeated diagonals. Exterior multiplication gives the monomial
up to sign, with no factorial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{descent}]
The trivial image case follows from Lemma~\ref{mon}. For
$H=\operatorname{Gal}(FK'/K')$ of order two the integral lattice
restricted to $H$ is a sign and a regular lattice. In fact write
the four coordinates as two regular orbits, with augmentation
$\varepsilon$ on each. The map
\[
            (x,y)\longmapsto(x,x+y)
\]
identifies their total augmentation kernel with
$\Z[H]\oplus\ker(\varepsilon)$. This integral change of basis
also works on varieties. A basis of the augmentation kernel
gives three maps $E^4/E\to E$ by integer row vectors, jointly
an isomorphism since differences from the first basis coordinate
give one such basis. The $H$-action in these coordinates swaps
two elliptic factors and negates the third. Hence the third
projection descends to the quadratic twist over $K'$.

In exterior cohomology use the two CM directions of each
coordinate. Balanced basis monomials are permuted up to sign.
An orbit of size two contributes just its signed orbit sum,
a trace of an algebraic class by Lemma~\ref{mon}. For a fixed
support each pair of swapped coordinates carries the same subset
of $\{+,-\}$. If $j$ letters belong to the sign coordinates and
$t$ pairs of individual letters are interchanged, the action
on the monomial is $(-1)^{j+t}$. Balance forces $j$ even.
It remains to realize fixed monomials with $t$ even, which may
contain letters from swapped coordinates. We give the reduction
explicitly below.

The difference between this situation and tensor powers of $H^1$
is essential. A fixed wedge can use both members of a transposed
pair. Regard a pair of plus letters in the two coordinates of
$\operatorname{Res}_{FK'/K'}E$ as a positive doublet, and define a
negative doublet likewise. The remaining letters are singletons
on the twisted elliptic factors.

Two opposite doublets are algebraic together. To see this, on
the two split coordinates that have been chosen, one from each
doublet, take the pure opposite-sign pair class of Lemma~\ref{mon}.
Choose a sequence of actual integral cycle combinations tending
to it $2$-adically. For each cycle combination $Z$ the exterior
product of $Z$ and its conjugate on the corresponding two
conjugate groups of variables is represented by an invariant
cycle, since the variables are disjoint and conjugation exchanges
the two products. Such cycles descend: coefficients are constant
on each orbit of prime components, and separable base change of
each descended integral component has multiplicity one. Passing to
the limit is legitimate since the image with $R$ coefficients is
a submodule of a finite free $R$-module and hence closed. If both
doublets occupy the same pair of coordinates, use two copies first
and pull back by the diagonal. This gives the asserted class up
to sign. Opposite singletons are algebraic by Lemma~\ref{mon}.

After removing these pairs only doublets of one sign and
singletons of the other remain. The number of doublets is even.
Thus the only further classes needed are
\begin{equation}\label{doubletest}
  \text{two doublets of one sign and four singletons of the other}.
\end{equation}
Use two distinct restriction factors and four distinct twist
factors inside $A^4$, pulling back by projections to these factors.
Mapping from a larger power to this product by independently
selecting its factors realizes every required placement. Conversely
the two prescribed classes are themselves invariant, so their
algebraicity is necessary. This proves the criterion over $K'$
when its image has order two. With $H^1$ in every slot no doublet
can occur. Thus all such classes descend over $K'$, with no extra
test. On one copy of $A$ at most one doublet of each sign can
occur, so descent there is also unconditional.

Over $K$, trace after restriction to a quadratic subfield multiplies
by two. This proves the assertion for the degree-one slots and
for one copy. Over $F$ all classes are algebraic, giving the
multiplier four in general. At an odd split prime the identical
split argument over $F$ permits division by four, proving
Theorem~\ref{descent}.
\end{proof}

\begin{prop}[Geometric return in degree one]\label{georet}
Under the CM hypotheses, allow permutation labels from finite
sets for $G$, counting only copies of $A$ at each input.
For balanced degree-one words of arbitrary length the minimum
nonzero permutation rank for a full return by algebraic diagrams
of bounded input length is two. Two copies of $A$ per input
suffice.
\end{prop}
\begin{proof}
Take an intermediate quadratic extension $K'/K$.
Over it the fixed degree-one monomials of the descent proof
use only the twist and are products of pair classes. Every
other orbit contributes the trace of a product of pair classes
over $F$. Attach a common embedding of $F$ to all traces of
individual pairs by equality tensors, summing only over embeddings
extending the chosen embedding of $K'$. Tag the twist pairs
by that embedding of $K'$ as well. For a $K$-invariant target
this gives its tensor product with the constant vector of
the two embeddings, or with their identity if the open label
is duplicated. These are algebraic operations: the labels are
the cohomology of finite \'etale schemes, equality is the
diagonal and the map of labels is the finite morphism of
spectra. The same construction works for sums by linearity.
For rank one the return would give the original generation
problem, contradicted by the projection argument of
Theorem~\ref{ng} and Proposition~\ref{essential24} allowing
internal permutation labels. In the CM case that argument
takes the two eigendirections as basis, so even the one
balanced ordering detects the obstruction.
\end{proof}

\section{Which tests are necessary?}\label{ptest}
Let $N_n^i$ be the trace from $F$. It lies in $C_n^i$ by
Lemma~\ref{mon}. Its projection onto each summand of \eqref{word14}
is precisely the norm, independently for each summand. The reason
is that over $F$ each chosen balanced monomial can be realized with
zero components elsewhere. By Theorem~\ref{stable24} and its proof,
\begin{equation}\label{full14}
 T_n^i/N_n^i \simeq \bigoplus_{|a|=|c|=i} S^{s(a,c)},\qquad
 S^s=\widehat H^s(G,R).
\end{equation}
The orders and ranks are explicit. In degree zero $S^0=R/4$.
For $s>0$ its dimension over $\F_2$ is $h_{s-1}$ by universal
coefficients. For $s<0$ it is $h_{-s-1}$ by homology, with
$S^{-1}=0$. Testing jointly modulo two in \eqref{full14} is
necessary and sufficient by Nakayama. For the larger submodule
$B_n^i$ of cohomological transfers the negative ranks follow by
the dual restriction calculation in Proposition~\ref{essential24}
(which computes the transfer quotient even in small degrees).
In positive degrees each subgroup of order two is a retract,
so restriction onto it is surjective. Transfer of a restriction
is multiplication by two, hence zero. In degree zero transfer
has image $2R/4R$. This proves the dimension formula. For $s=-1$ both sides
vanish. The degree-zero transfer calculation uses the trivial
module, transported through the same stable isomorphisms.
Restriction carries these isomorphisms to stable isomorphisms
over subgroups since free modules restrict to free modules.
For a
pure balanced degree-one component every proper transfer is
algebraic by the proof of Theorem~\ref{descent}, with no other
components. This assertion only uses that particular component.

\subsection{A bounded test for nonnegative degrees}
Call a nonzero exterior exponent of one CM sign a letter, keeping the two signs on each copy separate.
Its charge is the signed exponent, positive for the first
character. Total charge zero is exactly balance. For $s\ge0$
pair all $U$ letters with as many $U^\vee$ letters, using
the coevaluation. This gives stable isomorphisms since the rank
is three. A letter of exponent $j$ has charge $j$ or $-j$ according
to its sign. A coevaluation joins exponents one and two, so
each resulting pair has charge $\pm1$ or $\pm3$.
Exterior cubes are units of charge $\pm3$. Exponent zero costs
no position.

We record a useful way of packing opposite signs on the same
copy and then separating them geometrically. Suppose a balanced
word is written with one exterior factor per copy and at most
four exterior factors of each sign. Put one of either sign on
each of at most four copies, using exponent zero where necessary.
The exterior multiplication maps from the two different signs
to the corresponding direct summand are isomorphisms. Short
surjectivity realizes the chosen pure class on this smaller
power. To separate two signs pull back by maps
\[
              (x,y)\longmapsto \alpha_j x+\beta_j y
\]
with $\alpha_j,\beta_j$ in the CM order tending $2$-adically
to the complementary sign idempotents. These are actual
endomorphisms on the quotient since they act on the four
coordinates and preserve the diagonal. On degree one the
pullbacks tend to the inclusion into the chosen factors.
Taking exterior powers and using closedness of the cycle
image proves the assertion in the limit. Repeating in all
slots gives the pure lifted tensor, without dividing by a
binomial coefficient or presuming integral K\"unneth projectors.
The reverse operation of merging opposite signs is ordinary
diagonal pullback.

First consider stable degree zero. Each coevaluation or unit
letter has charge $\pm1$ or $\pm3$. A minimal zero-sum list
consists of an opposite pair or three charges of one unit sign
and the opposite triple charge: remove opposite pairs, after
which the two magnitudes must have opposite signs. An opposite
pair fits the packing rule. For three unit charges and one
opposite exterior cube, each unit charge has one exterior
letter of each sign, so again at most four of either sign are
needed. If the opposite triple charge is a coevaluation, replace
it temporarily by the cube of that sign. Realize also the
coevaluation times a cube of the other sign. Contract the two
cubes by the top pairing, a unit. This leaves the desired
coevaluation. Products realize every stable degree-zero
generator, since a word of degree zero is stably the unit and
all the identifications used are isomorphisms. The possible
scalar in $R/4$ is odd and has an inverse in $R$. Norm
corrections are algebraic. Thus all degree-zero components
are realized in arbitrary length.

In positive degrees reduction is injective. The two degree-two
generators reduce to $x^2,y^2$ in $\F_2[x,y]$, where $x,y$ have
degree one. The integral Bockstein of $xy$ reduces to
$x^2y+xy^2$ by the derivation rule and the cyclic calculation.
The monomials in $x^2,y^2$ and their products with this cubic
are independent in their respective degrees and have the
dimensions in \eqref{full14}. Thus degrees two and three
generate, and $S^1=0$.

Choose one balanced word for each of these two degrees.
For degree two take two $U^\vee$ letters of opposite signs.
For degree three take three $U^\vee$ letters of signs $+,+,-$
and two coevaluation pairs of charge $-1$ each. This uses four
positive and three negative exterior letters. The packing rule
realizes representatives of every stable generator on these
words. Products on their concatenations realize spanning
sets in every positive degree.

To move such a class on a balanced word $W$ to a prescribed
balanced word $T$ of the same stable degree, realize an
isomorphism in the stable category by a tensor on
$W^\vee\otimes T$. Here the dual of each slot is represented
by the complementary exterior exponents $(3-a_j,3-c_j)$.
These exponents reverse both charge and stable degree. The
resulting balanced word has degree zero, so an invariant lift
of the isomorphism has just been realized. Contract with $W$
and correct by norms. For each degree one may choose a common
concatenation for the generating monomials since the degree-two
generators are represented on the same word and the cubic is
used at most once. This proves the assertion on all nonnegative
degrees.

\subsection{One cofinal family for all negative degrees}
Take a balanced component of degree $s<0$, with $u$ occurrences
of $U$ of prescribed signs. Let $u_+,u_-$ count these two signs separately,
so $u=u_++u_-$. Take $N=2r$ in the proposed sequence
so large that $r\ge\max(u_+,u_-)$ and $N+s\ge2$. Permute the prescribed
balanced degree-one word $W_N$ to include those $u$ letters.
Call its $N-u$ remaining letters extra. Make a second word $Q$
out of all remaining target letters and the Poincar\'e duals
of the extra letters. A dual is placed in degree five, with
exponents $(2,3)$ or $(3,2)$, so its charge is opposite and its
stable degree is $+1$. Hence $Q$ is balanced and has degree $N+s$.
It is realized by the preceding argument.

Contract all extra slots with their duals. On the stable quotients
this gives, up to units, the multiplication
\[
                  S^{-N}\otimes S^{N+s}\longrightarrow S^s .
\]
It is onto. Fix any nonzero class of degree $N+s$.
Such a class exists since $N+s\ge2$ and $h_j>0$ for $j>0$.
When $s=-1$ the target vanishes.
Multiplication by it on $S^{-s}$ is injective, by reduction into
the polynomial domain in positive degrees. The perfect pairing
in Theorem~\ref{stable24} and associativity give surjectivity on
the dual groups. The contractions are realized by diagonal pullback
and pushforward, and merging different signs works as before.
In this argument the evaluation between complementary
exterior factors is an isomorphism in the stable category
after cancellation of the corresponding dual pair, since the
ranks of $U$ and $U^\vee$ are odd. Permutations change the
result only by units. Norm corrections are algebraic.
Conversely full surjectivity realizes
the entire required family. To get the family it suffices to
lift the indicated basis elements modulo proper transfers with
all other components zero modulo \emph{norms}. One subtracts norms
and then transfers in the selected component. This proves
Theorem~\ref{test}.

\begin{prop}[An exponential base and a uniform bound]\label{exp14}
Under the CM hypotheses one can always take $D=2$ in the
per-position bound $D^n T_n^i\subseteq C_n^i$. Moreover,
the uniform multiplier two works if full surjectivity holds
through length four.
\end{prop}
\begin{proof}
For $n=1$ use Theorem~\ref{descent}. For $n\ge2$ the multiplier
four divides $2^n$. Under the extra hypothesis all nonnegative
degrees have been realized, and every other summand in
\eqref{full14} is killed by two.
\end{proof}

\subsection{A rank dichotomy and a single cycle in growing length}
\label{hankel}
Write $\mathcal P=\F_2[X,Y]$ with ordinary grading, with the
two variables corresponding to the coordinate Chern classes.
Identify
$\mathcal P_r$ for $r\ge1$ with $S^{2r}$ via the two Chern classes.
Use the perfect pairing of Theorem~\ref{stable24} to identify
$S^{-2r}=\mathcal P_r^*$, with values in $2R/4R=\F_2$. On $A^{2r}$ take
the degree-one component with $r$ plus signs followed by $r$
minus signs, with twist $r$. Write $L_r\subset \mathcal P_r^*$ for the
cycle image on this component modulo norms.

There is no ambiguity about projecting cycles here. On each
factor first apply $1-[0]^*$, for $[0]$ the constant zero
endomorphism of $A$. This kills degree zero and is the identity
on positive degrees. Since the total degree is $2r$, every
surviving slot has degree exactly one. The two CM projectors
are then obtained by limits of endomorphism pullbacks. Thus
$\mathcal P_r^*/L_r$ is a direct summand of the actual cycle cokernel.
This argument uses the equality of total degree and length.

\begin{theorem}[Rank dichotomy]\label{dicho}
Assume the CM hypotheses and surjectivity through length four.
Exactly one alternative holds.
\begin{enumerate}
\item Every cycle map is onto and $\dim L_r=r+1$ for every $r$.
\item There is a nonzero homogeneous ideal $J\subset (XY(X+Y))$
in $\mathcal P$ such that $L_r=J_r^\perp$ for $r\ge1$.
For an integer $e\ge3$ and all sufficiently large $r$,
\[
 \dim L_r=e,\qquad (\F_2)^{r+1-e}
                   \text{ is a direct summand of } T_{2r}^r/C_{2r}^r .
\]
\end{enumerate}
Consequently $D=1$ if and only if the dimensions of $L_r$ are
unbounded. Equivalently one may require unbounded ranks of the
matrices
\[
    \mathcal H_q(\lambda)=
    \big(\lambda(X^{i+j}Y^{2q-i-j})\big)_{0\le i,j\le q},
               \qquad \lambda\in L_{2q},
\]
allowing just one cycle in each chosen length $4q$.
\end{theorem}
\begin{proof}
Let $J_0=0$ and $J_r=L_r^\perp$ in $\mathcal P_r$. For $t\ge1$ every homogeneous polynomial $f\in \mathcal P_t$
can be realized on the word dual to $t$ extra plus and $t$
extra minus slots by the nonnegative result. Contracting those
slots in a representative of $\lambda\in L_{r+t}$ gives the
functional $g\mapsto\lambda(fg)$ in $L_r$ by the stable pairing.
Any ambiguity is an odd scalar and acts as one on the binary
groups. Hence $\mathcal P_tJ_r\subset J_{r+t}$. This proves that $J$
is an ideal. The transfers from the three order-two subgroups in these components
are algebraic. Orthogonality to them is vanishing on the three
rational lines as in Proposition~\ref{essential24}, giving
$J\subset (XY(X+Y))$.

If $J=0$, all the pure components are realized modulo norms
and hence exactly. Theorem~\ref{test} applies. Conversely any
failure forces $J\ne0$. Let $g$ be a homogeneous greatest
common divisor of a finite homogeneous generating list of $J$,
and put $e=\deg g$. The ideal generated after division by $g$
has no common zero on the projective line over the algebraic
closure: a common point would give a common linear factor
there and, by conjugation, a nonconstant common divisor over
$\F_2$. Thus the quotient by this divided ideal is finite
dimensional, since its radical contains $(X,Y)$. It follows
that $J_r=g\mathcal P_{r-e}$ in large degree. Subtraction of dimensions
gives the asserted constant $e$. The direct summand statement
follows from the geometric projection above.

Finally the rows of $\mathcal H_q(\lambda)$ lie in $L_q$
by contraction with degree-$q$ monomials. A bounded family
of dimensions therefore bounds all ranks. Under full
surjectivity one can choose the functional extracting the
coefficient of $X^qY^q$. The matrix has ones precisely on its
anti-diagonal and rank $q+1$. This proves the equivalence.
Integral cycles suffice for each binary witness since reduction
of a finite $R$-linear combination can be matched by integer
coefficients.
\end{proof}

\subsection{A finite test and the exact eventual matrix rank}
The Hankel criterion also gives quantitative information before
one knows whether ranks are unbounded. Write $J=\bigoplus_j J_j$
for the ideal constructed in the proof of Theorem~\ref{dicho},
including the possibility $J=0$.

\begin{theorem}[Detection at finite length]\label{finitehankel}
Under the hypotheses of Theorem~\ref{dicho}, for every $n\ge1$,
\[
 \begin{aligned}
 J_n=0 &\quad\Longleftrightarrow\quad
 T_m^i=C_m^i\ \text{for every }1\le m\le n\text{ and all }i,\\
 (\F_2)^{\dim J_n}&\quad\text{is a direct summand of }T_n^n/C_n^n .
 \end{aligned}
\]
A single $\lambda\in L_{2q}$ with $\rk\mathcal H_q(\lambda)=k$
certifies surjectivity through length $k-1$ if $k\ge2$.
In the second alternative of Theorem~\ref{dicho},
\[
 \max_{\lambda\in L_{2q}}\rk\mathcal H_q(\lambda)=e
                   \qquad\text{for all sufficiently large }q .
\]
\end{theorem}
\begin{proof}
On $A^n$ take the component with exponents $(1,1)$ on every
copy. Exterior product identifies it with the pure ordered
component on $A^{2n}$ defining $L_n$. In one direction the map
is pullback along the $n$ diagonals. In the other direction use
the limiting CM endomorphisms of the packing argument to split
each copy into a plus and a minus slot. More explicitly, the
pullback on $H^1$ sends a plus vector to the first slot and a
minus vector to the second. On the exterior algebra this is
multiplicative. An exponent pair $(a,c)$ therefore contributes
degrees $a$ and $c$ in these two output slots. Apply $1-[0]^*$ on
every output slot. In total degree $2n$ only degree one survives
on each of the $2n$ slots, and the complementary idempotents
ensure the prescribed signs. Thus the composite starting from
$A^n$ projects onto the stated summand. The composite starting
from the pure ordered component is its identity, using the
same ordering in the exterior product and its inverse.
Both maps preserve cycle images by closedness. Since all
norms on the pure component are algebraic, its quotient
$\mathcal P_n^*/L_n$ splits off the middle cycle cokernel on $A^n$,
and has dimension $\dim J_n$. In particular surjectivity on
this power forces $J_n=0$.

Conversely, suppose $J_n=0$. For $1\le m\le n$ multiplication
by $X^{n-m}$ sends $J_m$ injectively into $J_n$, hence $J_m=0$.
All pure components defining $L_m$ are therefore realized exactly.
For a balanced component on $A^m$ of negative stable degree $s$,
each sign occurs in at most $m$ letters of type $U$. If $s=-2m$
all exponent pairs are $(1,1)$, already treated. The value
$s=-2m+1$ is impossible. It would require exactly one exponent
to change from one to zero or three, destroying balance.
In every other negative degree take $N=2m$ in the contraction
argument of Section~\ref{ptest}. The pure word contains enough
letters of each sign, and $N+s\ge2$. The construction only
needs this sign-by-sign count to place the prescribed letters.
Nonnegative degrees have already been realized under the
four-factor hypothesis. This proves the equivalence.

The rows of the displayed matrix in Theorem~\ref{dicho}
belong to $L_q$. In the basis $(X^jY^{q-j})_{0\le j\le q}$
the row of index $i$ is the functional
$z\mapsto\lambda(X^iY^{q-i}z)$. If $J_d$ contains a nonzero $f$ with
$1\le d<k$, then $d\le q$ and $f\mathcal P_{q-d}\subseteq J_q$, whence
$\dim L_q\le(q+1)-(q-d+1)=d<k$. This is impossible. Thus
$J_{k-1}=0$ when $k\ge2$, proving the finite certificate.

Finally take $q$ so large that $J_q=g\mathcal P_{q-e}$ and
$J_{2q}=g\mathcal P_{2q-e}$ with $q\ge e$, for the polynomial $g$
of degree $e$ above. The upper bound follows from $\dim L_q=e$.
For the reverse bound write $g=X^a h(X,Y)$ with $X\nmid h$.
For $d=q,2q$ the maps
\[
 \mathcal P_d\longrightarrow
 B=\F_2[u]/(u^a)\ \times\ \F_2[v]/(h(1,v)),\qquad
 f\longmapsto(f(u,1),f(1,v))
\]
have kernel $g\mathcal P_{d-e}$. Indeed the first condition detects
divisibility by $X^a$ and the second detects divisibility by
$h$ by homogenizing, since $\deg h(1,v)=e-a$. These factors
are coprime. The target has dimension $e$, so both maps are
onto by dimension, and they preserve multiplication from
degrees $q,q$ to degree $2q$. On a quotient by a monic
polynomial of degree $l>0$ use the functional extracting the
coefficient of degree $l-1$ in the unique remainder. Its product
pairing is perfect, since a nonzero remainder of degree $j$
pairs nontrivially with the monomial of degree $l-1-j$.
Sum the two functionals on $B$, omitting any zero factor.
Pulling this sum back in degree $2q$ gives an element of
$J_{2q}^\perp=L_{2q}$ whose product matrix on $\mathcal P_q$ has rank
$e$. In the monomial basis this is exactly the required Hankel
matrix.
\end{proof}

The first residual test modulo transfers pairs with the cubic
$XY(X+Y)$. Under the four-factor hypothesis the finite test
already forces $J_3=J_4=0$. In particular any first failure
under that hypothesis is in length at least five.
\section{Scope and open questions}
There is no uniform bound on input size for the full Tate lattice
in Theorem~\ref{ng}. Whether geometric cycles supply all missing
directions over $K$ is open here. Theorem~\ref{test} replaces many
different infinite tests by one tower. For $r=3$ its first
residue is dual to the cubic binary form $XY(X+Y)$ in the
degree-two generators of the group cohomology. A lift in this
degree alone does not imply lifts in larger degrees. The tests
\eqref{doubletest} concern the intermediate fields. Resolving them
would imply $2T_n^i\subset C_n^i$ over $K$ in every degree.

\section{Code and reproducibility}
The exact binary norm ranks and transfer checks through length
eight are reproduced by \texttt{pcheck24.py}. The program
\texttt{dual\_checks.py} checks $7\,168$ pairs of synthetic
functionals and principal ideals, in generator degrees three
through six and for $1\le q\le7$. These calculations, using
the Python standard library with assertions enabled, are
independent of the proofs. The synthetic functionals are
not geometric cycle witnesses.
The supplementary script \texttt{hankel.py} tests the finite-rank identities of Theorem~\ref{finitehankel} on synthetic data over the two-element field. It does not construct a geometric class or establish the small-power input.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908677}{10.5281/zenodo.25908677}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}